\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,graphicx}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\definecolor{ink}{HTML}{193452}
\definecolor{jade}{HTML}{00685D}
\definecolor{muted}{HTML}{637483}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,unicode]{hyperref}
\usepackage{bookmark}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\operatorname{ind}}

\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Indices and counts of central configurations]{Morse indices, bifurcations and counts of equal-mass planar central configurations}
\author{Kefeng Liu}
\address[Kefeng Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{kefengliu@cqut.edu.cn}
\author{Yangshanshan Liu}
\address[Yangshanshan Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{lyss6133@126.com}
\date{\today}
\makeatletter
\@ifundefined{subjclassname@2020}{\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother
\hypersetup{pdfauthor={Kefeng Liu and Yangshanshan Liu},pdftitle={Morse indices, bifurcations and counts of equal-mass planar central configurations}}
\begin{document}
\begin{abstract}
We count labeled planar central configurations of equal masses modulo rotations for the force factor $r^{-A}$. For six bodies and sufficiently large $A$, a five-cycle gives $M_A(t)\equiv4t^2\pmod{5}$ for the index polynomial whenever the labeled count is finite, disproving Hampton's proposed formula. We prove independently that at least $9384$ nondegenerate classes exist for all sufficiently large $A$ and also at $A=34$. Near the centered pentagons the count drops from $1584$ to $144$ across $A_*=23.58688893659649\ldots$. The global change remains open. For five bodies we recover the local branches underlying Yang's counts of $474$ at the centered-square crossing and $594$ on either nearby side. We locate both hexagon crossings and a unique index transition on $A>2$ for each regular $N$-gon with $7\le N\le32$. The Newtonian index counts use the known classification for five through seven bodies and give lower bounds for eight and nine.
\end{abstract}
\maketitle

\section{Introduction}

Consider $n$ unit masses at distinct points $q_i$ of the plane. With $r_{ij}=|q_i-q_j|$, the equations of motion are
\[
 \ddot q_i=\sum_{j\ne i}r_{ij}^{-A}(q_j-q_i),\qquad A\ge2.
\]
In a central configuration these accelerations point toward the center of mass with a common proportionality factor. Such configurations give relative equilibria by uniform rotation. We put the center of mass at zero and choose the scale so that the factor is $n$. We thus seek
\begin{equation}\label{cc}
 nq_i=\sum_{j\ne i}r_{ij}^{-A}(q_i-q_j).
\end{equation}
These equations are the critical point equations for
\[
 f_A(q)=\frac12\sum_i |q_i|^2+\frac1n\sum_{i<j} U_A(r_{ij}),\qquad
 U_A(r)=\begin{cases}r^{2-A}/(A-2),& A>2,\\-\log r,&A=2.\end{cases}
\]
Here $A=3$ is Newtonian. Our normalization changes the potential in \cite{Ham19} by a positive factor. Near $A=2$ we can subtract $1/(A-2)$ from each pair potential for $A>2$.

We retain the labels and identify only configurations related by a proper rotation after the above normalization. Neither a reflection nor a permutation is an additional identification. Write $N_n(A)$ for the resulting count, with each distinct point counted once even at a degeneracy. The index is the number of negative eigenvalues of the Hessian on a slice transverse to rotations. Write $c_j$ for the number of classes of index $j$ and $c_j^{\rm nd}$ for the number that are also nondegenerate on the quotient. When $N_n(A)$ is finite put $M_A(t)=\sum_j c_jt^j$, so $M_A(1)=N_n(A)$. We call a parameter regular if every class is nondegenerate. A \emph{shape} further identifies reflections and permutations. We write $P_N$ for a regular $N$-gon and $C_N$ for the same polygon with one more mass at its center. In both symbols the subscript counts the outer vertices.

\subsection*{The two six-body configurations}
The regular hexagon $P_6$ changes index twice. The index of the centered pentagon $C_5$ determines the six-body index polynomial modulo five whenever the count is finite. These statements address distinct predictions in \cite[Conjs.~1 and 4]{Ham19}. For six bodies and all sufficiently large $A$, Conjecture~4 predicts
\begin{equation}\label{pred}
 M_A(t)=384+1440t+2520t^2+2520t^3+1080t^4 .
\end{equation}

\begin{thm}\label{main}
For six unit masses and all sufficiently large $A$, if $N_6(A)$ is finite then
\[
 M_A(t)\equiv4t^2\pmod5.
\]
In particular, \eqref{pred} is false.
\end{thm}

Section~\ref{fivecycle} proves the congruence by computing the index of the four classes fixed by a five-cycle. The next result locates the transition at which this index changes.

\begin{thm}\label{localmain}
There is a unique exponent $A_*$ at which $C_5$ is degenerate, and
\[
 23.5868889365964923<A_*<23.5868889365964924 .
\]
For $A>A_*$ the congruence of Theorem~\ref{main} holds whenever the count is finite. In a fixed union of small neighborhoods of the $144$ labeled copies of $C_5$, the counts immediately below and above $A_*$ are respectively $1584$ and $144$.
\end{thm}

\begin{thm}\label{largecount}
For six unit masses, for all sufficiently large $A$ and also at $A=34$,
\[
 (c_0^{\rm nd},\ldots,c_4^{\rm nd})\ge (960,2160,2664,2520,1080)
\]
componentwise. In particular, there are at least $9384$ labeled classes.
\end{thm}

This bound needs no finiteness assumption. The predicted total in \eqref{pred} is $7944$. Section~\ref{finite} treats $A=34$ directly. Section~\ref{limits} continues contact configurations, including a grid with a degenerate limiting Hessian. These arguments give no common continuation threshold at $34$.

Hampton's Conjecture~6 asks whether the total count can decrease as $A$ increases. For five bodies Yang~\cite[Thm.~1]{Yan26} reports a smaller total at the critical exponent $A_c$ of the centered square $C_4$ than at any sufficiently close exponent on either side. Each degenerate configuration counts once at $A_c$. Our six-body comparison concerns the two punctured sides of a different crossing and is local in configuration space. A finite, nondecreasing six-body total would require a gain of at least $1440$ elsewhere. We neither exclude that compensation nor assume global regularity on either side.

\subsection*{Relation to the conjectures}
Hampton~\cite[\S\S3.3--3.5]{Ham19} describes both five-body bifurcations numerically and gives candidate configurations at $A=20$ for six bodies and at $A=3$ for seven through nine bodies. He also compares the Newtonian data with earlier computations by Ferrario. Table~\ref{conjectures} compares the predictions in \cite{Ham19} with the results proved here.

\begin{table}[htbp]
\caption{Hampton's conjectures and the scope of the results.}\label{conjectures}
\centering\small
\begin{tabular}{@{}c@{\quad}>{\raggedright\arraybackslash}p{.27\linewidth}@{\quad}>{\raggedright\arraybackslash}p{.62\linewidth}@{}}
\toprule
No. & Prediction & Results and scope\\
\midrule
1 & One transition $A_N$ for each $P_N$, $N>4$, with $A_N$ decreasing to $2$ & Hampton's spectrum already contradicts the predicted index near $2$ for $N=6$. We locate both hexagon crossings and prove uniqueness and strict ordering for $7\le N\le32$ on $A>2$.\\[3pt]
3 & Five-body polynomials in three ranges & Local changes at $P_5,C_4$ agree with the prediction. We recover Yang's square branches. The full intervals require further exclusions.\\[3pt]
4 & Six bodies at $A=3$ and for large $A$ & The Newtonian count uses \cite{MZ19}. A five-cycle disproves the large-$A$ formula analytically. Contact certificates and a grid yield the lower bound.\\[3pt]
5 & Newtonian polynomials for $n=7,8,9$ & Using \cite{MZ19} gives equality for seven. Interval tests give coefficientwise lower bounds for eight and nine.\\[3pt]
6 & Monotonicity in $A$ & Yang's five-body comparison includes a critical fiber. The six-body local loss does not decide monotonicity between regular parameters.\\
\bottomrule
\end{tabular}
\end{table}

Section~\ref{crossings} isolates the five determinant zeros. Section~\ref{local} uses terms through degree five to exhaust the nearby branches. For large $N$, Section~\ref{polygon} also locates a crossing approaching $2$ for one mode in a shrinking interval. This does not establish uniqueness for arbitrary $N$. Sections~\ref{finite} and~\ref{limits} give the counts, and Section~\ref{reproduction} gives the interval bounds used in the computer-assisted parts of the proofs.

\section{Fourier blocks and the five-cycle}\label{fivecycle}
We use a unit outer radius. Write $\epsilon=0$ for $P_N$ and $\epsilon=1$ for $C_N$, so $n=N+\epsilon$. Set
\[
 \theta_j=2\pi j/N,\quad d_j=2\sin(\pi j/N),\quad b=(A-2)/2,\qquad
 L_k=\sum_{j=1}^{N-1}\frac{1-\cos(k\theta_j)}{d_j^A}.
\]
With $\lambda=L_1+\epsilon$, the unit configuration is critical for $F=\lambda\sum |q_i|^2/2+\sum_{i<j}U_A(r_{ij})$. Scaling it by $(\lambda/n)^{1/A}$ gives a critical point of $f_A$. The two Hessians differ by a positive factor.

\begin{lemma}\label{blocks}
After translations, rotations and dilations are removed, the blocks for $2\le k\le\lfloor N/2\rfloor$ are
\[
 B_k=
 \begin{pmatrix}
 \lambda+b(\epsilon+L_{k-1}) &(1+b)(\lambda-L_k)\\
 (1+b)(\lambda-L_k)&\lambda+b(\epsilon+L_{k+1})
 \end{pmatrix}.
\]
Count each twice, except once if $2k=N$. For $k=1$ the remaining directions are positive for $P_N$. For $C_N$ include two copies of
\[
 B_1^c=\begin{pmatrix}
 \lambda+(N+1)b &\sqrt{N+1}(1+b)\\
 \sqrt{N+1}(1+b)&\lambda+b(1+L_2)
 \end{pmatrix}.
\]
\end{lemma}
\begin{proof}
Represent planar vectors by complex numbers. An edge $u$ and the difference $\delta$ of the endpoint variations contribute
\[
 |u|^{-A}\left(b|\delta|^2+(1+b)
     \Re\left(\frac{\bar u^2}{|u|^2}\delta^2\right)\right).
\]
Write the outer variations as $z_j=\sum_{\ell\bmod N}c_\ell e^{\ii\ell\theta_j}$ and divide the quadratic form by $N$. Orthogonality gives $bL_\ell|c_\ell|^2$ from the first term. The second retains only $\ell+\ell'=2\bmod N$. Indeed,
\[
 -e^{-\ii\theta}(1-e^{\ii(1+k)\theta})(1-e^{\ii(1-k)\theta})
       =2(\cos k\theta-\cos\theta).
\]
The resulting off-diagonal coefficient is $(1+b)(L_1-L_k)$. Edges to a fixed center add $b$ on the diagonal and $1+b$ off it. The real and imaginary parts give congruent forms. If $2k=N$ the two modes coincide, and the real and imaginary parts of a single coefficient give the two eigenvalues of $B_k$.

For $k=1$ the constant coefficient $c_0$ represents translation when $\epsilon=0$. When $\epsilon=1$ fixing the center of mass gives central variation $-Nc_0$. The constant difference on the central edges is then $(N+1)c_0$. Using $\sqrt{N+1}\,c_0$ as coordinate gives $B_1^c$. Translations are positive. The $k=0$ dilation and rotation have eigenvalues $A\lambda$ and zero.
\end{proof}

\subsection{The five-cycle obstruction to Conjecture 4}
\begin{proof}[Proof of Theorem~\ref{main}]
For $C_5$ put $\varphi=(1+\sqrt5)/2$, $D=(5-\sqrt5)/2$, $z=\varphi^{-2b}$, $m=D^{-b}(1+z)$ and $l=D^{-b}(\varphi^2+\varphi^{-2}z)$. Then $(L_1,L_2,L_3)=(m,l,l)$. Since $0<l-m=D^{-b}(\varphi-\varphi^{-1}z)<\varphi<2$, the off-diagonal entry of $B_2$ has modulus less than $1+b$, whereas both diagonal entries are at least $1+b$. Thus $B_2$ is positive definite. Also
\[
 \det B_1^c=-5(b+1)+O((1+b)^2D^{-b}).
\]
As $D>1$, the determinant is eventually negative. Its trace is positive, so the two copies give index two for all sufficiently large $A$.

Let $\sigma=(1\,2\,3\,4\,5)$ act on the rotation classes of six labeled bodies. A fixed class realizes $\sigma$ by a rotation of order five. The sixth point is its center and the others form a regular pentagon. The rotation from label one to label two has angle $2\pi j/5$ for $j=1,2,3,4$. Each choice determines exactly one labeled class because \eqref{cc} fixes the scale. These four fixed classes have index two. All other orbits have length five and constant index. This proves the congruence. Already the constant coefficient $384\equiv4\pmod5$ in \eqref{pred} is impossible.
\end{proof}

This proof uses no interval estimates. For any odd prime $p$, the same reasoning for $p$ or $p+1$ bodies gives $M_A(t)\equiv-t^{\ind Q}\pmod p$ with $Q=P_p$ or $C_p$ respectively, provided the counts are finite and include $Q$.

\section{Five simple crossings}\label{crossings}

Here simplicity means that a single Fourier block has a simple determinant zero. A repeated block gives a two-dimensional kernel. Keep $\varphi,D,z,m,l$ as above and put $x=3^{-b}$, $y=4^{-b}$ and $u=2^{-1-b}$. The following expressions give the relevant determinants up to positive factors.
\begin{align*}
 P_6,\ k=3:\quad &4(1+b)x+y-4,\\
 P_6,\ k=2:\quad &(b+2)xy+(8b+4)x+(9b+6)y+2x^2-6,\\
 P_5,\ k=2:\quad &(10b+8)z+(\sqrt5-1)z^2-\sqrt5-1,\\
 C_4,\ k=1:\quad &(5b^2+4b+1)u+(5b+2)u^2+2(b+1)u^3+u^4-b-1,\\
 C_5,\ k=1:\quad &-5(b+1)+(2+7b)m+m^2+b(1+6b)l+bml .
\end{align*}
Indeed the factors multiplying these expressions are respectively $(12b+y+8)/4$, $(1+b)/2$, $(1+b)D^{-2b}/2$, $4$ and $1$. Substitute $(L_1,L_2,L_3)=(1+x+y/2,3+x,4+y/2)$ for $P_6$, $(m,l,l)$ for $P_5,C_5$, and $(L_1,L_2)=(2u+2u^2,4u)$ for $C_4$. For $C_4$ the other block is positive since $0<L_2<2(1+L_1)$.
\subsection*{The centered square and Yang's equation}
With $u=2^{-A/2}$ and $b=A/2-1$, four times the fourth expression is exactly the polynomial in $u$ appearing in \cite[\S1]{Yan26},
\[
 C(A)=(5A^2-12A+8)u+(10A-12)u^2+4Au^3+4u^4-2A
      =\det B_1^c\quad\text{for }C_4 .
\]
Write $A_c$ for its zero. Yang brackets it by $7.563672008373<A_c<7.563672008374$. Our smaller bracket is given below. We prove uniqueness of each of the five crossings on $A\ge2$.
\begin{prop}\label{roots}
Each expression has one zero on $b\ge0$, with strictly negative derivative there. The corresponding $A$ lies strictly between the following endpoints.
\begin{center}
\begin{tabular}{lrr}
\toprule
Mode & Lower endpoint & Upper endpoint\\
\midrule
$P_6,3$ & $2.9672145132962660$ & $2.9672145132962661$\\
$P_6,2$ & $4.8568296855137554$ & $4.8568296855137555$\\
$P_5,2$ & $6.7552984132554606$ & $6.7552984132554607$\\
$C_4,1$ & $7.5636720083733427$ & $7.5636720083733428$\\
$C_5,1$ & $23.5868889365964923$ & $23.5868889365964924$\\
\bottomrule
\end{tabular}
\end{center}
\end{prop}
\begin{proof}
The first function decreases strictly. The positive terms of the second and third decrease for $b\ge1$. On $[0,1]$ a positive affine function times an exponential is log-concave and is bounded below by its smaller endpoint value. Hence $(8b+4)x+(9b+6)y\ge4+15/4$ and $(10b+8)z\ge18/\varphi^2$.

Divide the last two expressions by $1+b$. The positive terms of the fourth quotient decrease for $b\ge2$. For instance,
\[
 \frac{10b+4}{5b^2+4b+1}-\frac1{1+b}<\frac23<\log2 .
\]
For the fifth quotient use $m'/m,l'/l\le-\log D$. On $b\ge4$ the logarithmic derivative of $b(1+6b)/(1+b)$ is less than $2/b-1/(1+b)\le3/10<\log D$. The other positive terms have smaller logarithmic growth before the exponential factors are included.

For $C_4$ and $C_5$ divide $[0,2]$ and $[0,4]$ into $20$ and $40$ intervals of length $1/10$, respectively. On each interval evaluate the increasing polynomial factors of the positive terms at the left endpoint, and the decreasing factors and negative terms at the right endpoint. The resulting lower bounds for the original expressions exceed $0.05$ for $C_4$ and $1.6$ for $C_5$. For each of the five rows, substitution of the two displayed rational endpoints into $b=A/2-1$ gives a positive value of the corresponding expression on the left and a negative value on the right. The interval estimates in Section~\ref{reproduction} also give $\log 2>2/3$, $\log 3>1$ and $\log D>3/10$.
\end{proof}

All traces are positive. The crossings for $P_6$ have multiplicities one and two. Its indices on the three successive open ranges are $0,1,3$. The failure of Conjecture~1 for six vertices near $A=2$ already follows by continuity from the positive quotient spectrum in \cite[Thm.~3]{Ham19}. Indeed, our first two expressions at $b=0$ equal $1$ and $8$. The calculations above locate both changes and give the full index sequence. The other three configurations each pass from index zero to index two. This proves the uniqueness of $A_*$ and the congruence asserted in Theorem~\ref{localmain}.

\section{Local branches and their indices}\label{local}

\subsection{Reduction in a reflection subspace}
Keep the unit-radius configuration $Q$ critical by using $\lambda(A)$ in $F$. Work on the slice $q-Q\perp\ii Q$. For a crossing $A_0$ in Proposition~\ref{roots}, let $K$ be the kernel of the sliced Hessian. In the slice solve the $K^\perp$ equations for $y=y(x,A)$, $x\in K$, by the analytic implicit function theorem. The reduced potential is $W(x,A)=F(Q+x+y(x,A))$. At a critical point on the slice $\nabla F$ is parallel to $\ii Q$ and perpendicular to $\ii q$ by rotation invariance. Since $\langle\ii q,\ii Q\rangle$ stays close to $\|Q\|^2>0$, the full gradient vanishes. Symmetric block elimination adds the constant index of the complement to the index of $W$.

Combine a reflection in a vertex axis with the corresponding permutation. For $C_4$ use also an axis through opposite edge midpoints. The fixed space is orthogonal to the rotation and intersects $K$ in a line. In that fixed space use one horizontal coordinate for each axial point and both coordinates of the upper member of each reflected pair. Write $D_0$ for the diagonal matrix of coordinate multiplicities, one or two. Let $G$ be the ordinary gradient of the restriction in these coordinates and $H=DG(Q)$ at $A_0$. Choose $Hv=0$, $v^TD_0v=1$, and put $C=D_0v$. Choose the sign so that the horizontal component is positive at the center when present, and at the first vertex otherwise. Along this line solve
\[
 q(s)=Q+sv+\sum_{j\ge2}v_js^j,\qquad
 G(q(s))=\rho(s)C,\qquad C^Tv_j=0\quad(j\ge2).
\]
Uniqueness in the complement equations implies that the solution is the restriction of the full reduction. Taking the scalar product with $q'(s)$ yields $\rho(s)=\partial_sW(sv,A_0)$.

With $\rho_j=[s^j]\rho(s)$ one bordered matrix suffices at every order,
\[
 \begin{pmatrix}H&-C\\ C^T&0\end{pmatrix}
 \binom{v_j}{\rho_j}
 =-\binom{[s^j]G(Q+sv+\cdots+v_{j-1}s^{j-1})}{0}.
\]
For a squared edge length $d(s)=\sum d_js^j$ put $a(s)=d(s)^{-A_0/2}$. From $da'=-(A_0/2)d'a$ we obtain
\[
 r d_0a_r=\sum_{j=1}^r\big((1-A_0/2)j-r\big)d_ja_{r-j}.
\]
To enclose $v$, first set the designated horizontal component to one and solve the remaining equations using the complementary principal submatrix of $H$. This submatrix is invertible by interval elimination. Since $H$ is singular, the omitted equation follows. The fact that the residual intervals contain zero serves only as a consistency check. We then normalize $v$ so that $v^TD_0v=1$. The bordered recurrence encloses each nonzero coefficient in Table~\ref{coeff} within $10^{-5}$ of the displayed value.

\begin{table}[ht]
\caption{Reduced gradient coefficients at the five crossings. Dashes indicate unused coefficients. Zeros follow from symmetry.}\label{coeff}
\centering\small
\begin{tabular}{llrrrl}
\toprule
Configuration & Mode or axis & $\rho_2$ & $\rho_3$ & $\rho_4$ & Image\\
\midrule
$P_6$ & $3$ & 0 & 2.147684 & --- & sign change\\
$P_6$ & $2$ & 0.794305 & --- & --- & $D_3$\\
$P_5$ & $2$ & 0 & 0.546190 & 0.319043 & $D_5$\\
$C_4$ & vertex & 0 & 2.917130 & --- & $D_4$\\
$C_4$ & edge & 0 & $-5.735652$ & --- & $D_4$\\
$C_5$ & $1$ & 0 & $-2.899692$ & 127.779835 & $D_5$\\
\bottomrule
\end{tabular}
\end{table}
\subsection{The two quartic coefficients for five bodies}
For $C_4$ we can compare the reduction directly with Yang~\cite[\S\S2 and 4]{Yan26}. With unit outer radius, $\lambda=1+2u+2u^2$ and a kernel vector of unit Euclidean length in the full configuration space, our normalization is $v^TD_0v=1$. Taking the vertex ray as $\theta=0$, write the quartic part as
\[
 r^4\big(B_a+(B_d-B_a)\sin^2(2\theta)\big).
\]
Each coefficient of the potential is one quarter of the cubic coefficient of the reduced gradient on the corresponding line. Applying the recurrence on the vertex and edge axes, respectively, gives
\begin{align*}
 B_a&\in[2.91713049,2.91713050]/4\subset(0.7292,0.7294),\\
 B_d&\in[-5.73565206,-5.73565205]/4\subset(-1.4340,-1.4338).
\end{align*}
The outer intervals are Yang's. Thus the vertex and edge directions here correspond to the axial and diagonal directions there. We recompute this case by the same recursion as the other crossings. For the six-body centered pentagon the first angular term will instead have degree five.
\subsection{Exhaustion of the small branches}
For a two-dimensional kernel the cyclic generator acts by rotation through $2\pi k/N$ up to orientation, as follows from the Fourier modes $1\pm k$ and the simultaneous rotation of the plane. A reflection acts by conjugation. The image is $D_d$, $d=N/\gcd(k,N)$. In a complex coordinate $x=re^{\ii\theta}$ take the positive real ray along the chosen $v$ (the vertex choice for $C_4$). The Taylor monomials $x^p\bar x^q$ satisfy $p-q=0\bmod d$ and occur in conjugate pairs. The first possible angular term is $\gamma r^d\cos d\theta$. At $A_0$ its coefficient is $\rho_2/3$ for $d=3$, $\rho_4/5$ for $d=5$, and the difference of the vertex and edge values of $\rho_3$ divided by eight for $d=4$. It is nonzero in every case. The absence of cubic invariants for $d=4,5$ gives the indicated zeros. For the one-dimensional kernel a sign change forces the reduced potential to be even.

Joint analyticity in $x,A$ gives uniform absolute convergence of the angularly differentiated series on a smaller disk and a smaller closed parameter interval about $A_0$. The same holds with an extra factor $j$ on the $j$th harmonic, by shrinking the disk once more. Using $|\sin(jd\theta)|\le j|\sin(d\theta)|$ gives uniformly
\[
 W_\theta=r^d\sin(d\theta)\big(-d\gamma+O(r+|A-A_0|)\big).
\]
Thus every nearby nonzero critical point lies on a reflection ray. Let $\mu(A)$ be the scalar quadratic eigenvalue of $W$. At $A_0$ it vanishes and $\mu'<0$, by the simple determinant crossing in each copy and the invertibility of the complementary block. On each ray the radial equation after division by $r$ reads
\[
 \mu(A)+h r^{j-1}+O(r^j+|A-A_0|r)=0,
\]
where $j$ is the first nonzero order in the reduced gradient at $A_0$ and $h$ is its signed coefficient on that ray. Solving for $A$ gives $A-A_0\sim-h r^{j-1}/\mu'(A_0)$. Analyticity gives strict monotonicity for small $r>0$. The radial second derivative has sign $h$, the angular one has sign $-\gamma\cos d\theta$, and the mixed derivative vanishes by reflection. In dimension one use the same radial test on both half-lines. There are finitely many rays and labeled base points. Choose a common radius within the monotonicity range of every ray. At that radius all branch parameters differ from $A_0$. Shrink the parameter interval so that none is reached. Take the complementary coordinate ball inside the uniqueness domain of the implicit function theorem and the kernel radius small enough that the graph stays in its interior. The same argument works at any smaller radius after shrinking the parameter interval again. Thus no critical point meets the boundary, each small branch occurs exactly once on its indicated side and only the base point remains at $A_0$. The scale change to \eqref{cc} is smooth in $A$. By nesting smaller and larger such neighborhoods at $A_0$ we obtain the same counts in fixed, disjoint neighborhoods in the normalized quotient.
\begin{prop}\label{localcounts}
For each crossing take fixed small disjoint neighborhoods as above. For $A$ sufficiently close to the crossing on either punctured side, their combined index polynomials, including the symmetric copies, are as follows.
\begin{center}\small
\begin{tabular}{lrrr}
\toprule
Mode & Copies & Below & Above\\
\midrule
$P_6,\ k=3$ &120&$120$&$240+120t$\\
$P_6,\ k=2$ &120&$120t+360t^2$&$360t^2+120t^3$\\
$P_5,\ k=2$ &24&$24$&$120+120t+24t^2$\\
$C_4,\ k=1$ &30&$30+120t$&$120t+30t^2$\\
$C_5,\ k=1$ &144&$144+720t+720t^2$&$144t^2$\\
\bottomrule
\end{tabular}
\end{center}
\end{prop}
\begin{proof}
At the first hexagon crossing both half-lines produce minima above the crossing. At the second, the complement already has one negative direction. The cubic term alternates on the six rays. Three solutions on each side have opposite radial and angular signs and thus index two.

For $P_5$ the ten rays give solutions above the crossing with positive radial sign and five angular signs of each kind. For $C_4$ the four vertex rays give saddles above the crossing, and the four edge rays give saddles below. For $C_5$ the negative quartic term puts all ten solutions below the crossing with negative radial sign. The quintic term splits them equally between indices one and two. Multiply by $n!/N$ in each row, since the symmetric shape has $N$ rotations and admits reflection. The neighborhoods are in the labeled quotient, so there is no further quotient on the rays.
\end{proof}

\subsection{What changes in the count}
\emph{Five bodies.} The two changes in Proposition~\ref{localcounts} are $96+120t+24t^2$ and $-30+30t^2$, the differences between the successive polynomials in \cite[Conj.~3]{Ham19}. Each row preserves its value at $t=-1$. The predicted formulas on whole intervals would also require control of the other configurations.

At $A_c$ the four diagonal saddles below give way to four axial saddles above, as in \cite[\S4]{Yan26}. Each of the $30$ labeled squares therefore contributes five points on either punctured side and just one at $A_c$. The local totals are $150,30,150$. For the global count Yang~\cite[Thm.~1]{Yan26} reports
\[
 N_5(151/20)\ge594>474=N_5(A_c),\qquad
 N_5(A)=594\quad(0<|A-A_c|\ll1).
\]
The $444$ regular points outside the square neighborhoods at $A_c$ persist, giving $444+30=474$ at $A_c$ and $444+150=594$ on each nearby side. At $151/20$ Yang gives only a lower bound, without asserting that this parameter lies in that neighborhood. Yang counts each degenerate point once, so the comparison includes a singular parameter. It leaves open the question of a decrease between two regular parameters. We have not reproduced the global exclusion in \cite[\S3]{Yan26}. The local counts above are independent of that exclusion and of the reported totals.

\emph{Six bodies.} The final row proves Theorem~\ref{localmain}. Each of the $144$ copies of $C_5$ has ten additional solutions below $A_*$ and none above. Thus the count in these neighborhoods falls from $1584$ to $144$ on passing from one punctured side to the other. For a finite nondecreasing total, the complement must gain at least $1440$ points between the two parameters. If every complementary solution at $A_*$ were nondegenerate, compactness (Section~\ref{finite}), the absence of boundary solutions and local uniqueness would keep the complementary count constant near $A_*$. We have not ruled out simultaneous degeneracies there. This local loss alone does not give a six-body global counterexample to \cite[Conj.~6]{Ham19}.

\section{The index of a regular polygon}\label{polygon}

\begin{thm}\label{many}
For $7\le N\le32$ the polygon $P_N$ has exactly one degenerate exponent $A_N$ on $A>2$. We have
\[
 4=A_7>A_8>\cdots>A_{32}>2,\qquad
 \ind P_N=\begin{cases}N-5,&2<A<A_N,\\N-3,&A>A_N.\end{cases}
\]
At $A_N$ the extra kernel has dimension two. At $A=2$ the heptagon also has a two-dimensional extra kernel and index zero.
\end{thm}
\begin{proof}
For $u=k(N-k)$ the endpoint sums satisfy
\[
 L_k(2)=u/2,\qquad L_k(4)=u(u+2)/24\qquad(0\le k\le N).
\]
Indeed the centered second difference in $k$ is $\sum_{j=1}^{N-1}d_j^{2-A}\cos(k\theta_j)=2L_1(A)-L_k(A-2)$. At $A=2$ this is $-1$ for $1\le k<N$. At $A=4$ use the first formula and $L_1(4)=(N^2-1)/24$, obtained by differentiating $N\cot(Nx)=\sum_{j=0}^{N-1}\cot(x+j\pi/N)$ and taking the finite part at zero. The boundary values $L_0=L_N=0$ determine both solutions. For $N=7$ the determinant of $B_3$ vanishes at $b=0$ and that of $B_2$ at $b=1$, in agreement with \cite[Thm.~3 and Lemma~2]{Ham19}. The checks below establish uniqueness on $A>2$ and control the other modes.

To bound the determinants uniformly in $b$, replace each $L_k$ by $T_k=d_1^{2b}L_k$, with chord indices reduced modulo $N$,
\[
 T_k=\sum_{1\le j\le N/2} U_{kj}e^{-b\ell_j},\qquad
 U_{kj}=\frac{d_{kj}^2}{d_j^2(1+\mathbf1_{2j=N})},\qquad
 \ell_j=\log(d_j^2/d_1^2).
\]
Write $F_k$ for the rescaled determinant. Since $T_i$ and $-T_i'$ are nonincreasing, their endpoint values bound them throughout any subinterval of $[0,16]$. Substitution gives interval bounds for $F_k$ and $F_k'$. For $k\ge3$ successive bisection gives a partition on each part of which either $F_k<0$ or $F_k'<0$ with nonpositive left endpoint value. Equality at the left endpoint occurs only for $N=7$, $k=3$, $b=0$.

For $k=2$ and $N>7$, $25$ bisections of $[0,1]$ give a bracket with strictly positive left value and strictly negative right value. For $N=7$ use the singleton $\{1\}$. On subdividing $[0,16]$ as above, each subinterval meeting the bracket has $F_2'<0$ or lies to one side of the root with a strict sign throughout. On the left and right of the bracket the signs are respectively positive and negative, either by direct enclosure or by monotonicity from the nearer endpoint. The brackets are strictly ordered by $N$.

For $b\ge16$ retain only the term $j=1$. With $a=U_{k-1,1}$, $c=U_{k+1,1}$, $d=1-U_{k1}$ the resulting determinant is $c_0+c_1 b$, where $c_0=1-d^2$ and $c_1=a+c-2d^2$. The quadratic term vanishes because $ac=d^2$ by the sine product identity. Interval evaluation of the chord ratios gives $c_0,c_1<0$ for every block. To bound the remaining terms, put $B=16$, $\delta=e^{-B\ell_2}$, and set
\[
 (a_j,c_j',d_j')=
 (U_{1j}+B U_{k-1,j},U_{1j}+B U_{k+1,j},(1+B)(U_{1j}-U_{kj})).
\]
Let $X,Y,Z$ be the sums of the absolute values of these three columns over $j\ge2$. The error is at most
\[
 (|a_1|Y+|c_1'|X+2|d_1'|Z)\delta+(XY+Z^2)\delta^2.
\]
Indeed $\ell_j\ge\ell_2>1$ for $j\ge2$ and each majorant $b^i e^{-s\ell_2 b}$, $i\le2$, $s=1,2$, decreases from $B$ onwards. For every block this error is less than $-c_0-Bc_1$. Counting the negative eigenvalues with the multiplicities of Lemma~\ref{blocks} proves the theorem.
\end{proof}

\subsection{Two limiting regimes}
We first rederive the eventual index of $P_N$ from \cite[Thm.~4]{Ham19}. For fixed $N\ge5$ divide the $L_j$ by $2d_1^{-A}$. Only $1-\cos(j\theta_1)$ remains up to exponentially small terms. Writing $c=\cos\theta_1$, $d=\cos k\theta_1$, the quadratic coefficient in $b$ in the resulting leading determinant cancels, and the linear coefficient is $2(d-1)(c^2+c-d-1)<0$, since $d\le2c^2-1$. Consequently $\ind P_N=N-3$ eventually. For $N\ge7$ we have $d_1<1$, so adding the center gives exponentially small relative changes in these blocks. Both diagonal entries of $B_1^c$ dominate its off-diagonal entry, giving $\ind C_N=N-3$ eventually as well. For $C_6$ the limits $L_1,L_2,L_3\to1,3,4$ instead give positive definite limits after division of the blocks by $b$.

\begin{prop}
For all sufficiently large $N$, the $k=2$ block of $P_N$ crosses zero exactly once on $0\le b\le4/N$, at $A=2+4/N+o(1/N)$.
\end{prop}
\begin{proof}
Use probability weights proportional to $d_j^{-2b}$ for $1\le j<N$. Let $m_b,V_b$ be the mean and variance of $X_j=\cos\theta_j$. The identities $L_2/L_1=2(1+m_b)$ and $L_3/L_1=\mathbb E_b(1+2X)^2$ give
\[
 G_N(b)=\frac{\det B_2}{4(1+b)L_1^2}=bV_b-m_b(1+m_b).
\]
Now $m_0=-1/(N-1)$ and $V_0\to1/2$. For $Y(\theta)=-2\log(2\sin(\theta/2))$ we have $m'_0=\operatorname{Cov}_0(X,Y)\to1$ since $\int_0^{2\pi}Y\cos\theta\,\dd\theta=2\pi$ by parts. The bound $d_j\ge4\min(j,N-j)/N$ controls the first two absolute logarithmic moments by integrable endpoint majorants. The truncated endpoint contributions tend uniformly to zero. On $0\le b\le4/N$ the weights relative to uniform weights tend uniformly to one. Differentiating expectations therefore gives uniform bounds for $m_b''$ and $V_b'$. Thus $G_N'=-1/2+o(1)$ uniformly and $NG_N(0)\to1$. This proves the assertion within the stated interval.
\end{proof}

\section{Counts at finite exponents}\label{finite}

\begin{thm}\label{newtoncounts}
At $A=3$ the following rows give the number of shapes, the coefficients in order of increasing index, and the total labeled count. The rows for $5,6,7$ are exact and all these solutions are nondegenerate. For $8,9$ each entry is a lower bound realized by nondegenerate solutions.
\begin{center}\small
\begin{tabular}{crlr}
\toprule
$n$& Shapes & Coefficients & Total\\
\midrule
5&5&$(54,120,120,60)$&354\\
6&9&$(384,840,1080,960,360)$&3624\\
7&14&$120(7,84,132,105,84,35)$&53640\\
8&20&$720(8,56,224,301,210,112,28)$&676080\\
9&42&$5040(81,216,384,732,746,396,168,36)$&13905360\\
\bottomrule
\end{tabular}
\end{center}
At the indicated larger exponents the following are lower bounds.
\[
\begin{array}{ccl r}
 n&A& (c_0^{\rm nd},\ldots,c_{n-2}^{\rm nd}) &\text{Total}\\ \hline
 5&20&(120,240,174,60)&594\\
 6&20&(384,1440,2520,2520,1080)&7944\\
 6&34&(960,2160,2664,2520,1080)&9384
\end{array}
\]
\end{thm}
\begin{proof}
Here we label the bodies from $0$ to $n-1$. Fix $y_0=0$, $x_0>0$ and delete the $y_0$ component of $\nabla f_A$ to obtain $g$. Since $\sum_i q_i\wedge\nabla_i f_A=0$, a zero of $g$ solves the full system. Transversality to rotations gives the quotient index from $Dg$. Start the full Hessian with the identity and for each edge $u=q_i-q_j$ add the matrix
\[
 \frac{r_{ij}^{-A}}n\left(A\frac{uu^T}{r_{ij}^2}-I_2\right)
\]
to both diagonal blocks and subtract it from both cross blocks. Then delete the corresponding row and column.

For each candidate center $p$ let $X,Y$ be the closed boxes of radii $10^{-19},10^{-28}$ about $p$ in the maximum norm. Interval Gauss--Jordan elimination encloses $B=Dg(p)^{-1}$. Taking the maximum of the absolute row sums for the matrix norm gives
\begin{equation}\label{contraction}
 \sup_{q\in X}\|I-BDg(q)\|_\infty<1/2,\qquad
 \|Bg(p)\|_\infty<10^{-28}/2.
\end{equation}
Thus $q\mapsto q-Bg(q)$ contracts each box into itself. The unique root in $X$ lies in $Y$, and $Dg$ is invertible throughout $X$. For inertia, pivot on a diagonal interval $h$ excluding zero and replace the remaining block $K$ by $K-ww^T/h$, with $w$ the remaining pivot column. Congruence identifies the index with the number of negative pivots. Intervals for $\sum_i|q_i|^2$ on the inner boxes are pairwise disjoint at each fixed $n,A$, distinguishing the shapes.

To count symmetries, an orthogonal symmetry must send some $q_j=(a,b)$ to $q_0$. The candidate maps on $(u,v)$ are
\[
 (u,v)\longmapsto\frac{(au+bv,\ \pm(av-bu))}{\sqrt{a^2+b^2}} .
\]
Reject incompatible squared radii and candidates for which some image meets no target box in $Y$. Each remaining candidate gives a unique bijection of the points, and after permutation each image lies strictly inside the free coordinates of $X$. The first ordinate is exactly zero by the formula. As the transformed root solves the same system, uniqueness in $X$ proves the symmetry.

With $r$ rotations the contribution is $n!/r$ if there is a reflection and $2n!/r$ otherwise. Reflection in the supporting line counts for a collinear shape. For example $P_5$ and $C_4$ give $24+30=54$ Newtonian minima. Summing these multiplicities separately for each index over the verified boxes gives the stated lower bounds. The rows at $A=20$ test configurations in the regime illustrated in \cite[\S\S3.3--3.4, Figs.~2--3]{Ham19}. The row at $A=34$ proves the fixed-exponent assertion of Theorem~\ref{largecount}. The six-body value $7944$ at $A=20$ is a lower bound at one exponent. It cannot establish the large-exponent formula \eqref{pred}.

For the Newtonian upper bounds we use Moczurad and Zgliczy\'nski~\cite[Thm.~1 and Table~4]{MZ19}. Their quotient also identifies reflections and permutations. The lists in their supplement~\cite[Appendix~A.1 and \S\S A.2.3--A.2.5]{MZ19} contain $5$, $9$ and $14$ shapes, respectively, and exhaust the first three Newtonian rows. The candidate identifiers in these rows correspond to the position numbers in A.1. We use the numbers of shapes, since a search can encounter the same shape several times. Nondegeneracy is discussed in \cite[\S5.1]{MZ19}. The present tests also certify it on the rotation slice and give the indices. We have not repeated the global exclusion. For eight and nine bodies, \cite[Thm.~2]{MZ19} already gives examples without a line of reflection symmetry. Our bounds, although they reach every coefficient in \cite[Conj.~5]{Ham19}, leave completeness open.
\end{proof}

\begin{cor}\label{compact}
The labeled counts and indices in the first three Newtonian rows persist in an open neighborhood of the masses and exponent. The labeled lower bounds for eight and nine bodies persist as well.
\end{cor}
\begin{proof}
For positive masses put $M=\sum_i m_i$ and use the potential
\[
 f_{A,m}(q)=\frac12\sum_i m_i|q_i|^2+
           \frac1M\sum_{i<j}m_im_jU_A(r_{ij}) .
\]
Dividing its $i$th gradient equation by $m_i/M$ gives $Mq_i=\sum_{j\ne i}m_j r_{ij}^{-A}(q_i-q_j)$. Its ordinary Hessian is symmetric and defines the index on each rotation slice. On compact parameter sets with positive masses and $A\ge2$ the normalized solutions are compact. Indeed, if the shortest distance $\delta$ went to zero, pass to a subsequence with limits of all $r_{ij}/\delta$ in $[1,\infty]$ and of the parameters. Let $S$ be the bounded-ratio class containing a shortest edge. Subtract two equations in $S$ and multiply by $\delta^{A-1}$. The left side is $O(\delta^A)$ and the exterior terms tend to zero. Translate within $S$, divide coordinates by $\delta$ and pass to the limit. All internal acceleration vectors are equal, hence zero by their weighted sum. Pairing with the limiting positions gives the contradiction $\sum_{i<j\in S}m_i m_j r_{ij}^{2-A}>0$ in the rescaled variables. The distance lower bound then gives a position bound by the equations.

For each labeled point choose a nonzero vertex as the anchor of a rotation slice. Each certified solution continues uniquely on its slice by the implicit function theorem, with constant index. There are finitely many such points, so one parameter neighborhood works for all of them. We retain the labels also for the perturbed masses. A sequence of extra solutions approaching one of the first three parameter values would have a limiting Newtonian solution, contradicting this local uniqueness. This argument does not give an explicit neighborhood radius.
\end{proof}

\section{Contact limits and the large-exponent lower bound}\label{limits}

\subsection{Necessary conditions}
We return to unit masses. To study the limit raised in \cite[\S5, Question~5]{Ham19}, project onto a diameter and order the projections. Each positive gap $g$ between consecutive projections splits the points into groups of sizes $k,n-k$ with projected means separated by $D'\ge g$. Sum \eqref{cc} on the right group and project. Internal forces cancel. The center of mass condition gives $k(n-k)D'$ on the left and the right side is at most $k(n-k)g^{1-A}$. Thus $g\le1$ and the diameter is at most $n-1$. Furthermore
\[
 n\sum_i |q_i|^2=\sum_{i<j}r_{ij}^{2-A}.
\]
As $A\to\infty$ every limiting distance is at least one and the weights $a_{ij}=r_{ij}^{-A}/n$ are bounded. Passing to a subsequence gives
\[
 q_i=\sum_{j\ne i}a_{ij}(q_i-q_j),\qquad
 a_{ij}\ge0,\quad r_{ij}\ge1,\quad a_{ij}(r_{ij}^2-1)=0 .
\]
These conditions permit zero weights on unit edges.

\subsection{Continuation with positive contact weights}
Let $E$ be all unit edges of a limit, suppose their weights are positive, and put $\tau=1/A$. Treat the contact weights as unknowns. In the slice of Section~\ref{finite} delete the same equation and set
\begin{align*}
 g_i&=q_i-\sum_{ij\in E}a_{ij}(q_i-q_j)
 -\frac1n\sum_{\substack{ij\notin E\\j\ne i}}r_{ij}^{-1/\tau}(q_i-q_j)=0,\\
 h_e&=\tfrac12\big((na_e)^{-2\tau}-r_e^2\big)=0,\qquad e\in E .
\end{align*}
The noncontact lengths stay above $1+\eta$ for some $\eta>0$. Their inverse powers extend smoothly by zero for $\tau\le0$. Write $R$ for the matrix of rows $D(r_e^2/2)$ and $L(a)$ for the weighted graph Laplacian. The limiting Jacobian restricted to the slice is
\[
 \mathcal K=\begin{pmatrix}I-L(a)\otimes I_2&-R^T\\-R&0\end{pmatrix}.
\]
If it is invertible the implicit function theorem gives a branch for every sufficiently large $A$. For $\tau>0$ the lower right block is diagonal with entries $-\tau(na_e)^{-2\tau}/a_e<0$. Its Schur complement is exactly the sliced Hessian of $f_A$, obtained by substituting $a_e=r_e^{-A}/n$. Hence along the branch
\begin{equation}\label{contactindex}
 \ind f_A=n_-(\mathcal K)-|E|.
\end{equation}

At $\tau=0$ the augmented system satisfies \eqref{contraction} in five boxes for $n=5$ and thirteen for $n=6$. Throughout each box the contact weights are positive and all noncontact lengths exceed one. Symmetric elimination gives the inertia of the nonsingular matrix $\mathcal K$, hence the branch index by \eqref{contactindex}. An upper bound on the rotational symmetry order suffices for a lower bound on multiplicity. Every rotation or reflection on a sequence of nearby shapes has a subsequential limit implementing the same permutation. Distinct rotations correspond to distinct permutations, which remain distinct because the limiting points do not collide. Hence upper bounds on rotations and exclusion of reflections at the limit suffice. Here the symmetry test of Section~\ref{finite} only needs to retain all candidates consistent with the boxes.

\subsection{A degenerate limit with six bodies}
\begin{prop}\label{grid}
For all sufficiently large $A$ there is a nondegenerate branch of index one converging to the unit $2$ by $3$ grid. It contributes at least $360$ labeled solutions.
\end{prop}
\begin{proof}
Impose reflection in both coordinate axes. Take the outer columns at $(\pm a,\pm h/2)$ and the middle column at $(0,\pm k/2)$. The four nearly horizontal edges have length $\ell=\sqrt{a^2+(h-k)^2/4}$. The two outer verticals have length $h$ and the middle one length $k$. At $(a,h,k)=(1,1,1)$ the derivative of $(\ell,h,k)$ is the identity. The three limiting weights are $1,1/2,1/2$. In the restricted bordered system the off-diagonal blocks are invertible since the edge multiplicities are positive and the three length differentials are independent. The implicit function theorem therefore gives a symmetric branch. The gradient is fixed by the same reflections, so vanishing on the fixed subspace implies the full equations.

With all noncontact terms omitted the exact solution is $a=6^{-\tau}$, $h=k=3^{-\tau}$, with the same three weights. On the full branch let the weight on each short diagonal be
\[
 B=\frac16\left(a^2+((h+k)/2)^2\right)^{-A/2}.
\]
The remaining noncontact weights are $o(B)$ by strict length separation. Substitution into the truncated system leaves a residual $O(B)$. The local inverse of that system has uniformly bounded derivative near $\tau=0$. Thus the three coordinates and weights differ from the truncated solution by $O(B)$, in particular $h-k=O(B)$.

Consider the Hessian $H_A$ on the ten-dimensional centered subspace. At the limiting grid the seven linear contact constraints impose four horizontal differences along rows and three vertical differences along columns. They are independent. Their kernel after centering is spanned by the horizontal shear $V$ with values $1,-1$ on the top and bottom rows, and the two vertical fields $W_1,W_2$ with values $(-1,0,1)$ and $(1,-2,1)$ on the columns. The vertical edges have weight $1/2$, so their Laplacian sends $V$ to $V$. On the two vertical fields the horizontal edges act by the three-vertex path Laplacian with eigenvalues $1,3$. Hence $I-L(a_e)\otimes I_2$ on these three fields has eigenvalues $0,0,-2$, respectively. The limiting rotation is $-V/2+W_1$.

Compress $H_A$ to the centered subspace perpendicular to both $\ii q$ and $V$. It has dimension eight. The longitudinal part from contacts is $A R_A^T D_A R_A$, where $R_A$ uses the current positions and $D_A$ has diagonal entries $a_e/r_e^2$. At the limit the restriction of $R_A$ to this subspace has kernel $\R W_2$, hence rank seven. By continuity the seven positive singular values stay bounded away from zero and all diagonal entries of $D_A$ have positive limits. Thus on the orthogonal complement of its moving kernel the longitudinal part is at least $cA$ times the squared norm. All remaining terms are bounded, since noncontact weights are $O(B)$ with $AB\to0$. On the kernel line the remaining form tends to $-2$ on unit vectors. Eliminating the seven positive directions changes this scalar by $O(1/A)$. The compression therefore has one negative eigenvalue and uniformly bounded inverse.

Along $V$ the endpoints of each nearly horizontal edge have identical velocities. The three vertical edges give only transverse terms. Their weights differ from $1/2$ by $O(B)$, leaving $O(B)$ after cancellation with the identity. On each of the four short diagonals the relative velocity is horizontal of length two. For an edge vector $u$ of this type, $|u\cdot\Delta V|=2a$ and $|u|^2=a^2+(h+k)^2/4$. The four longitudinal contributions sum to
\[
 4AB\,\frac{4a^2}{a^2+(h+k)^2/4}\sim 8AB .
\]
All other longitudinal contributions are nonnegative, and the remaining transverse terms are $O(B)$. Consequently
\[
 \|H_AV\|=O(AB),\qquad V^TH_AV\ge c'AB-O(B)>0 .
\]
Subtracting the component of $V$ along $\ii q$ leaves these expressions unchanged since $H_A\ii q=0$. The projected vector has nonzero limit. The correction from eliminating the preceding eight-dimensional compression is $O((AB)^2)=o(AB)$. This leaves one further positive direction on the rotation quotient and proves the index and nondegeneracy. The grid has only two rotations, giving at least $6!/2$ labeled solutions.
\end{proof}

\begin{figure}[htbp]
\centering
\resizebox{.95\linewidth}{!}{%
% Begin embedded gallery.tex (unchanged).
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[shift={(0.0000,-0.0000)}]
\coordinate (p0) at (1.520000,0.000000);
\coordinate (p1) at (-1.520000,0.000000);
\coordinate (p2) at (-0.912000,0.000000);
\coordinate (p3) at (-0.304000,0.000000);
\coordinate (p4) at (0.912000,0.000000);
\coordinate (p5) at (0.304000,0.000000);
\draw[muted,line width=.7pt] (p2) -- (p1);
\draw[muted,line width=.7pt] (p3) -- (p2);
\draw[muted,line width=.7pt] (p4) -- (p0);
\draw[muted,line width=.7pt] (p5) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p4);
\fill[jade] (p0) circle (2.3pt);
\fill[jade] (p1) circle (2.3pt);
\fill[jade] (p2) circle (2.3pt);
\fill[jade] (p3) circle (2.3pt);
\fill[jade] (p4) circle (2.3pt);
\fill[jade] (p5) circle (2.3pt);
\node[ink,font=\small] at (0,-1.48) {$1\quad \vert\quad 4\quad \vert\quad 360$};
\end{scope}
\begin{scope}[shift={(3.9300,-0.0000)}]
\coordinate (p0) at (1.421129,0.087331);
\coordinate (p1) at (-1.421129,-1.085000);
\coordinate (p2) at (0.341927,0.087331);
\coordinate (p3) at (-1.067245,0.673497);
\coordinate (p4) at (-0.069576,1.085000);
\coordinate (p5) at (-0.655742,-0.324172);
\draw[muted,line width=.7pt] (p2) -- (p0);
\draw[muted,line width=.7pt] (p4) -- (p2);
\draw[muted,line width=.7pt] (p4) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p1);
\draw[muted,line width=.7pt] (p5) -- (p2);
\draw[muted,line width=.7pt] (p5) -- (p3);
\fill[jade] (p0) circle (2.3pt);
\fill[jade] (p1) circle (2.3pt);
\fill[jade] (p2) circle (2.3pt);
\fill[jade] (p3) circle (2.3pt);
\fill[jade] (p4) circle (2.3pt);
\fill[jade] (p5) circle (2.3pt);
\node[ink,font=\small] at (0,-1.48) {$2\quad \vert\quad 3\quad \vert\quad 720$};
\end{scope}
\begin{scope}[shift={(7.8600,-0.0000)}]
\coordinate (p0) at (1.520000,-0.090099);
\coordinate (p1) at (-0.023779,-0.090099);
\coordinate (p2) at (-0.774340,-0.270297);
\coordinate (p3) at (0.748111,-0.090099);
\coordinate (p4) at (-1.520000,-0.469807);
\coordinate (p5) at (-0.555115,0.469807);
\draw[muted,line width=.7pt] (p2) -- (p1);
\draw[muted,line width=.7pt] (p3) -- (p0);
\draw[muted,line width=.7pt] (p3) -- (p1);
\draw[muted,line width=.7pt] (p4) -- (p2);
\draw[muted,line width=.7pt] (p5) -- (p1);
\draw[muted,line width=.7pt] (p5) -- (p2);
\fill[jade] (p0) circle (2.3pt);
\fill[jade] (p1) circle (2.3pt);
\fill[jade] (p2) circle (2.3pt);
\fill[jade] (p3) circle (2.3pt);
\fill[jade] (p4) circle (2.3pt);
\fill[jade] (p5) circle (2.3pt);
\node[ink,font=\small] at (0,-1.48) {$3\quad \vert\quad 3\quad \vert\quad 1440$};
\end{scope}
\begin{scope}[shift={(11.7900,-0.0000)}]
\coordinate (p0) at (1.520000,0.000000);
\coordinate (p1) at (0.532638,0.570054);
\coordinate (p2) at (-1.520000,0.000000);
\coordinate (p3) at (0.532638,-0.570054);
\coordinate (p4) at (-0.602467,0.676741);
\coordinate (p5) at (-0.602467,-0.676741);
\draw[muted,line width=.7pt] (p1) -- (p0);
\draw[muted,line width=.7pt] (p3) -- (p0);
\draw[muted,line width=.7pt] (p3) -- (p1);
\draw[muted,line width=.7pt] (p4) -- (p1);
\draw[muted,line width=.7pt] (p4) -- (p2);
\draw[muted,line width=.7pt] (p5) -- (p2);
\draw[muted,line width=.7pt] (p5) -- (p3);
\fill[jade] (p0) circle (2.3pt);
\fill[jade] (p1) circle (2.3pt);
\fill[jade] (p2) circle (2.3pt);
\fill[jade] (p3) circle (2.3pt);
\fill[jade] (p4) circle (2.3pt);
\fill[jade] (p5) circle (2.3pt);
\node[ink,font=\small] at (0,-1.48) {$5\quad \vert\quad 2\quad \vert\quad 720$};
\end{scope}
\begin{scope}[shift={(0.0000,-3.2600)}]
\coordinate (p0) at (1.052049,0.094524);
\coordinate (p1) at (-0.772652,-1.085000);
\coordinate (p2) at (0.187743,0.790119);
\coordinate (p3) at (-0.881800,1.085000);
\coordinate (p4) at (-1.052049,-0.011308);
\coordinate (p5) at (0.017494,-0.306189);
\draw[muted,line width=.7pt] (p2) -- (p0);
\draw[muted,line width=.7pt] (p3) -- (p2);
\draw[muted,line width=.7pt] (p4) -- (p1);
\draw[muted,line width=.7pt] (p4) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p0);
\draw[muted,line width=.7pt] (p5) -- (p1);
\draw[muted,line width=.7pt] (p5) -- (p2);
\draw[muted,line width=.7pt] (p5) -- (p4);
\fill[jade] (p0) circle (2.3pt);
\fill[jade] (p1) circle (2.3pt);
\fill[jade] (p2) circle (2.3pt);
\fill[jade] (p3) circle (2.3pt);
\fill[jade] (p4) circle (2.3pt);
\fill[jade] (p5) circle (2.3pt);
\node[ink,font=\small] at (0,-1.48) {$6\quad \vert\quad 1\quad \vert\quad 720$};
\end{scope}
\begin{scope}[shift={(3.9300,-3.2600)}]
\coordinate (p0) at (1.012319,0.000000);
\coordinate (p1) at (-0.072681,0.000000);
\coordinate (p2) at (-0.072681,-1.085000);
\coordinate (p3) at (-1.012319,0.542500);
\coordinate (p4) at (-1.012319,-0.542500);
\coordinate (p5) at (-0.072681,1.085000);
\draw[muted,line width=.7pt] (p1) -- (p0);
\draw[muted,line width=.7pt] (p2) -- (p1);
\draw[muted,line width=.7pt] (p3) -- (p1);
\draw[muted,line width=.7pt] (p4) -- (p1);
\draw[muted,line width=.7pt] (p4) -- (p2);
\draw[muted,line width=.7pt] (p4) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p1);
\draw[muted,line width=.7pt] (p5) -- (p3);
\fill[jade] (p0) circle (2.3pt);
\fill[jade] (p1) circle (2.3pt);
\fill[jade] (p2) circle (2.3pt);
\fill[jade] (p3) circle (2.3pt);
\fill[jade] (p4) circle (2.3pt);
\fill[jade] (p5) circle (2.3pt);
\node[ink,font=\small] at (0,-1.48) {$8\quad \vert\quad 1\quad \vert\quad 720$};
\end{scope}
\begin{scope}[shift={(7.8600,-3.2600)}]
\coordinate (p0) at (1.520000,0.113054);
\coordinate (p1) at (-1.520000,-0.907296);
\coordinate (p2) at (0.402186,0.113054);
\coordinate (p3) at (-0.678932,-0.171013);
\coordinate (p4) at (-1.465500,0.623229);
\coordinate (p5) at (-0.384382,0.907296);
\draw[muted,line width=.7pt] (p2) -- (p0);
\draw[muted,line width=.7pt] (p3) -- (p1);
\draw[muted,line width=.7pt] (p3) -- (p2);
\draw[muted,line width=.7pt] (p4) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p2);
\draw[muted,line width=.7pt] (p5) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p4);
\fill[jade] (p0) circle (2.3pt);
\fill[jade] (p1) circle (2.3pt);
\fill[jade] (p2) circle (2.3pt);
\fill[jade] (p3) circle (2.3pt);
\fill[jade] (p4) circle (2.3pt);
\fill[jade] (p5) circle (2.3pt);
\node[ink,font=\small] at (0,-1.48) {$9\quad \vert\quad 2\quad \vert\quad 1440$};
\end{scope}
\begin{scope}[shift={(11.7900,-3.2600)}]
\coordinate (p0) at (1.163361,0.155000);
\coordinate (p1) at (-0.447446,-1.085000);
\coordinate (p2) at (-1.163361,-0.155000);
\coordinate (p3) at (-0.715914,0.930000);
\coordinate (p4) at (0.000000,0.000000);
\coordinate (p5) at (0.447446,1.085000);
\draw[muted,line width=.7pt] (p2) -- (p1);
\draw[muted,line width=.7pt] (p3) -- (p2);
\draw[muted,line width=.7pt] (p4) -- (p0);
\draw[muted,line width=.7pt] (p4) -- (p1);
\draw[muted,line width=.7pt] (p4) -- (p2);
\draw[muted,line width=.7pt] (p4) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p0);
\draw[muted,line width=.7pt] (p5) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p4);
\fill[jade] (p0) circle (2.3pt);
\fill[jade] (p1) circle (2.3pt);
\fill[jade] (p2) circle (2.3pt);
\fill[jade] (p3) circle (2.3pt);
\fill[jade] (p4) circle (2.3pt);
\fill[jade] (p5) circle (2.3pt);
\node[ink,font=\small] at (0,-1.48) {$10\quad \vert\quad 0\quad \vert\quad 720$};
\end{scope}
\begin{scope}[shift={(0.0000,-6.5200)}]
\coordinate (p0) at (0.939638,0.000000);
\coordinate (p1) at (-0.939638,-1.085000);
\coordinate (p2) at (0.145362,0.000000);
\coordinate (p3) at (-0.939638,1.085000);
\coordinate (p4) at (-0.542500,-0.397138);
\coordinate (p5) at (-0.542500,0.397138);
\draw[muted,line width=.7pt] (p2) -- (p0);
\draw[muted,line width=.7pt] (p4) -- (p1);
\draw[muted,line width=.7pt] (p4) -- (p2);
\draw[muted,line width=.7pt] (p5) -- (p2);
\draw[muted,line width=.7pt] (p5) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p4);
\fill[jade] (p0) circle (2.3pt);
\fill[jade] (p1) circle (2.3pt);
\fill[jade] (p2) circle (2.3pt);
\fill[jade] (p3) circle (2.3pt);
\fill[jade] (p4) circle (2.3pt);
\fill[jade] (p5) circle (2.3pt);
\node[ink,font=\small] at (0,-1.48) {$12\quad \vert\quad 3\quad \vert\quad 240$};
\end{scope}
\begin{scope}[shift={(3.9300,-6.5200)}]
\coordinate (p0) at (1.520000,-0.128463);
\coordinate (p1) at (-1.520000,-0.642317);
\coordinate (p2) at (-0.173714,0.642317);
\coordinate (p3) at (-0.781714,-0.385390);
\coordinate (p4) at (-0.043429,-0.128463);
\coordinate (p5) at (0.738286,-0.128463);
\draw[muted,line width=.7pt] (p3) -- (p1);
\draw[muted,line width=.7pt] (p4) -- (p2);
\draw[muted,line width=.7pt] (p4) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p0);
\draw[muted,line width=.7pt] (p5) -- (p4);
\fill[jade] (p0) circle (2.3pt);
\fill[jade] (p1) circle (2.3pt);
\fill[jade] (p2) circle (2.3pt);
\fill[jade] (p3) circle (2.3pt);
\fill[jade] (p4) circle (2.3pt);
\fill[jade] (p5) circle (2.3pt);
\node[ink,font=\small] at (0,-1.48) {$13\quad \vert\quad 4\quad \vert\quad 720$};
\end{scope}
\begin{scope}[shift={(7.8600,-6.5200)}]
\coordinate (p0) at (1.520000,0.000000);
\coordinate (p1) at (-1.520000,0.000000);
\coordinate (p2) at (-0.556359,-0.556359);
\coordinate (p3) at (0.556359,0.556359);
\coordinate (p4) at (0.556359,-0.556359);
\coordinate (p5) at (-0.556359,0.556359);
\draw[muted,line width=.7pt] (p2) -- (p1);
\draw[muted,line width=.7pt] (p3) -- (p0);
\draw[muted,line width=.7pt] (p4) -- (p0);
\draw[muted,line width=.7pt] (p4) -- (p2);
\draw[muted,line width=.7pt] (p4) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p1);
\draw[muted,line width=.7pt] (p5) -- (p2);
\draw[muted,line width=.7pt] (p5) -- (p3);
\fill[jade] (p0) circle (2.3pt);
\fill[jade] (p1) circle (2.3pt);
\fill[jade] (p2) circle (2.3pt);
\fill[jade] (p3) circle (2.3pt);
\fill[jade] (p4) circle (2.3pt);
\fill[jade] (p5) circle (2.3pt);
\node[ink,font=\small] at (0,-1.48) {$14\quad \vert\quad 1\quad \vert\quad 360$};
\end{scope}
\begin{scope}[shift={(11.7900,-6.5200)}]
\coordinate (p0) at (1.520000,0.000000);
\coordinate (p1) at (-1.520000,0.000000);
\coordinate (p2) at (0.000000,0.877572);
\coordinate (p3) at (0.506667,0.000000);
\coordinate (p4) at (0.000000,-0.877572);
\coordinate (p5) at (-0.506667,0.000000);
\draw[muted,line width=.7pt] (p3) -- (p0);
\draw[muted,line width=.7pt] (p3) -- (p2);
\draw[muted,line width=.7pt] (p4) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p1);
\draw[muted,line width=.7pt] (p5) -- (p2);
\draw[muted,line width=.7pt] (p5) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p4);
\fill[jade] (p0) circle (2.3pt);
\fill[jade] (p1) circle (2.3pt);
\fill[jade] (p2) circle (2.3pt);
\fill[jade] (p3) circle (2.3pt);
\fill[jade] (p4) circle (2.3pt);
\fill[jade] (p5) circle (2.3pt);
\node[ink,font=\small] at (0,-1.48) {$15\quad \vert\quad 2\quad \vert\quad 360$};
\end{scope}
\begin{scope}[shift={(0.0000,-9.7800)}]
\coordinate (p0) at (0.939638,0.000000);
\coordinate (p1) at (-0.939638,-1.085000);
\coordinate (p2) at (-0.939638,1.085000);
\coordinate (p3) at (0.000000,0.542500);
\coordinate (p4) at (0.000000,-0.542500);
\coordinate (p5) at (-0.939638,0.000000);
\draw[muted,line width=.7pt] (p3) -- (p0);
\draw[muted,line width=.7pt] (p3) -- (p2);
\draw[muted,line width=.7pt] (p4) -- (p0);
\draw[muted,line width=.7pt] (p4) -- (p1);
\draw[muted,line width=.7pt] (p4) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p1);
\draw[muted,line width=.7pt] (p5) -- (p2);
\draw[muted,line width=.7pt] (p5) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p4);
\fill[jade] (p0) circle (2.3pt);
\fill[jade] (p1) circle (2.3pt);
\fill[jade] (p2) circle (2.3pt);
\fill[jade] (p3) circle (2.3pt);
\fill[jade] (p4) circle (2.3pt);
\fill[jade] (p5) circle (2.3pt);
\node[ink,font=\small] at (0,-1.48) {$16\quad \vert\quad 0\quad \vert\quad 240$};
\end{scope}
\begin{scope}[shift={(3.9300,-9.7800)}]
\coordinate (p0) at (-1.520000,-0.760000);
\coordinate (p1) at (-1.520000,0.760000);
\coordinate (p2) at (0.000000,-0.760000);
\coordinate (p3) at (0.000000,0.760000);
\coordinate (p4) at (1.520000,-0.760000);
\coordinate (p5) at (1.520000,0.760000);
\draw[muted,line width=.7pt] (p1) -- (p0);
\draw[muted,line width=.7pt] (p2) -- (p0);
\draw[muted,line width=.7pt] (p3) -- (p1);
\draw[muted,line width=.7pt] (p3) -- (p2);
\draw[muted,line width=.7pt] (p4) -- (p2);
\draw[muted,line width=.7pt] (p5) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p4);
\fill[jade] (p0) circle (2.3pt);
\fill[jade] (p1) circle (2.3pt);
\fill[jade] (p2) circle (2.3pt);
\fill[jade] (p3) circle (2.3pt);
\fill[jade] (p4) circle (2.3pt);
\fill[jade] (p5) circle (2.3pt);
\node[ink,font=\small] at (0,-1.48) {$G\quad \vert\quad 1\quad \vert\quad 360$};
\end{scope}
\begin{scope}[shift={(7.8600,-9.7800)}]
\coordinate (p0) at (1.031896,0.000000);
\coordinate (p1) at (0.243598,1.085000);
\coordinate (p2) at (-1.031896,0.670567);
\coordinate (p3) at (-1.031896,-0.670567);
\coordinate (p4) at (0.243598,-1.085000);
\coordinate (p5) at (-0.108940,0.000000);
\draw[muted,line width=.7pt] (p5) -- (p0);
\draw[muted,line width=.7pt] (p5) -- (p1);
\draw[muted,line width=.7pt] (p5) -- (p2);
\draw[muted,line width=.7pt] (p5) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p4);
\fill[jade] (p0) circle (2.3pt);
\fill[jade] (p1) circle (2.3pt);
\fill[jade] (p2) circle (2.3pt);
\fill[jade] (p3) circle (2.3pt);
\fill[jade] (p4) circle (2.3pt);
\fill[jade] (p5) circle (2.3pt);
\node[ink,font=\small] at (0,-1.48) {$C_5\quad \vert\quad 2\quad \vert\quad 144$};
\end{scope}
\begin{scope}[shift={(11.7900,-9.7800)}]
\coordinate (p0) at (1.252850,-0.000000);
\coordinate (p1) at (0.626425,1.085000);
\coordinate (p2) at (-0.626425,1.085000);
\coordinate (p3) at (-1.252850,0.000000);
\coordinate (p4) at (-0.626425,-1.085000);
\coordinate (p5) at (0.626425,-1.085000);
\draw[muted,line width=.7pt] (p1) -- (p0);
\draw[muted,line width=.7pt] (p2) -- (p1);
\draw[muted,line width=.7pt] (p3) -- (p2);
\draw[muted,line width=.7pt] (p4) -- (p3);
\draw[muted,line width=.7pt] (p5) -- (p0);
\draw[muted,line width=.7pt] (p5) -- (p4);
\fill[jade] (p0) circle (2.3pt);
\fill[jade] (p1) circle (2.3pt);
\fill[jade] (p2) circle (2.3pt);
\fill[jade] (p3) circle (2.3pt);
\fill[jade] (p4) circle (2.3pt);
\fill[jade] (p5) circle (2.3pt);
\node[ink,font=\small] at (0,-1.48) {$P_6\quad \vert\quad 3\quad \vert\quad 120$};
\end{scope}
\end{tikzpicture}
% End embedded gallery.tex.
}
\caption{Six-body limits at independent scales. Each triple gives the sample identifier, the index of the continued branch and a lower bound for its labeled count modulo rotations. Lines mark unit edges. The first thirteen panels show the contact limits with invertible $\mathcal K$. The last three show the grid $G$, $C_5$ and $P_6$. The limiting grid is degenerate. Its index label refers to large finite $A$.}\label{gallery}
\end{figure}

\subsection{Identifying and adding the branches}

Two of the six-body limits in Figure~\ref{gallery} consist of concentric equilateral triangles. Put $s=1/\sqrt3$. In sample $12$ the radii are $s,1+s$ and the triangles are aligned. The unit edges are the inner triangle and three radial segments. In sample $16$ the radii are $s,2s$ and the triangles differ by an angle $\pi/3$. Each outer vertex is then at unit distance from two inner vertices. All other distances exceed one, apart from the three sides of the inner triangle.

Write $u$ for the inner edge weight and $v$ for the weight on each edge joining the triangles. By reflection the tangential forces vanish. At an inner vertex the two inner edges contribute $3su$ radially. The outer and inner radial equations give
\[
\begin{array}{c|cc|cc}
 &\text{outer}&\text{inner}&u&v\\ \hline
12 & 1+s=v & s=3su-v &(2+\sqrt3)/3&1+s\\
16 & 2s=3sv & s=3su &1/3&2/3 .
\end{array}
\]
In the second row the cross edges have zero radial component at an inner vertex. With an outer vertex on the positive horizontal axis, the coordinates and weights above lie in the respective inner boxes of Section~\ref{reproduction}. Uniqueness identifies the enclosed roots. In each case there are three rotations and three reflections. With $J=\sum_i |q_i|^2$, the inertia calculation in \eqref{contactindex} gives
\[
\begin{array}{c|cccc}
 & J & |E| & n_-(\mathcal K) & \ind f_A \\ \hline
12 & 3(s^2+(1+s)^2)=5+2\sqrt3 & 6 & 9 & 3\\
16 & 3(s^2+4s^2)=5 & 9 & 9 & 0 .
\end{array}
\]
Thus each branch supplies at least $6!/3=240$ classes for sufficiently large $A$. At $A=34$ the two samples with these identifiers independently give $240$ classes each, with the same respective indices and symmetries. Matching these data does not establish continuation from $34$.

\begin{proof}[Completion of the proof of Theorem~\ref{largecount}]
Within each body count the contact boxes have disjoint $J$-intervals. For six bodies they also avoid $11/2$, the grid value. The rotation bounds for the contact limits are less than $n-1$, separating them from $P_n$ and $C_{n-1}$. These distinctions persist along the branches. The five and thirteen invertible limits contribute at least
\[
 \begin{array}{ccl}
 n=5 & (120,240,120,60) & 540,\\
 n=6 & (960,1800,2520,2400,1080) & 8760 .
 \end{array}
\]
For five bodies $P_5$ and $C_4$ add $54t^2$, giving at least $594$ classes. For six bodies the grid in Proposition~\ref{grid}, $C_5$ and $P_6$ add at least
\[
 360t+144t^2+120t^3.
\]
This gives the asserted coefficients and the total lower bound $8760+360+144+120=9384$. Only finitely many branches are used, so a single threshold suffices.
\end{proof}

\section{Interval estimates}\label{reproduction}

\subsection{Contraction bounds}
The computer-assisted counts use $127$ candidate configurations at finite exponents and $18$ candidate contact limits. In both systems let $p$ denote the center in the free coordinates, including the contact weights when present. The coordinates of $p$ are integer multiples of $10^{-38}$. With $g$ denoting the corresponding system and $B=Dg(p)^{-1}$, the bounds over all these boxes are
\[
 \sup_{q\in X}\|I-BDg(q)\|_\infty<5\cdot10^{-12},\qquad
 \|Bg(p)\|_\infty<5\cdot10^{-39}.
\]
The comparisons are made before rounding for display. For example, the largest upper bound for the second norm, at $A=3$, $n=8$, sample $3$, satisfies
\[
 499999984902585991413495264557\cdot10^{-68}<5\cdot10^{-39}.
\]
In particular, \eqref{contraction} holds for both systems.

\emph{Sample data.} For $A=3$ the $5$, $9$ and $14$ starting configurations for $n=5,6,7$ are based on the supplementary tables of \cite{MZ19}. Numerical searches supplied the remaining candidates. At $A=3$ there are $20$ and $42$ for $n=8,9$, at $A=20$ there are $7$ and $14$ for $n=5,6$, and at $A=34$ there are $16$ for $n=6$. We use five contact limits for $n=5$ and thirteen for $n=6$. The search history and the choice of contact graphs are only partially documented. The lower bounds require verified roots, without any assumption on the coverage of the searches.

The authors keep a separate table of the $145$ samples, indexed by system, exponent or limit, body count and local identifier. The input for each row consists of the ordered coordinates $(x_0,y_0,\ldots,x_{n-1},y_{n-1})$ with $y_0=0$ and, for a limit, the edges and their weights in matching order. Coordinates and weights are stored as integers in units of $10^{-38}$. Each row also records the negative pivot count, Morse index, rotation and reflection counts and labeled contribution. For contact limits the symmetry columns give upper bounds and the contributions are lower bounds. Repeating the individual box tests requires the centers and contact data in this table. It is held by the authors and has no public deposit at present.

\subsection{Rounding and truncation errors}

The interval endpoints are integer multiples of $10^{-68}$. Products and reciprocals are rounded outwards, and integer square roots enclose square roots. In the finite-exponent boxes we put $z=r_{ij}^2$ and evaluate
\[
 \frac{r_{ij}^{-A}}{n}=
 \begin{cases}
 1/(nz\sqrt z),&A=3,\\
 1/(nz^{10}),&A=20,\\
 1/(nz^{17}),&A=34 .
 \end{cases}
\]
These evaluations use no logarithms. In particular, eight Newtonian centers have a squared distance below $(7/9)^8$, outside the range of the following logarithm estimate.

For real powers in the crossing and polygon calculations we use $a^b=\exp(b\log a)$. After three square roots put $u=(a^{1/8}-1)/(a^{1/8}+1)$ and check $|u|\le1/8$. Then
\[
 \log a=16\sum_{j=0}^{35}\frac{u^{2j+1}}{2j+1}+R,\qquad
 |R|\le16(1/8)^{73}/(1-1/64)<10^{-63}.
\]
For the polygon determinants we use $\ell_j=4\log((d_j^2/d_1^2)^{1/4})$, taking two additional square roots before applying the preceding expansion. To enclose $\exp x$, divide $x$ by $64$ and verify that $|x/64|<1/2$. The Taylor polynomial of degree $48$ then has error less than $2/49!<10^{-62}$. Six squarings recover the desired exponential. For the polygon weights on $0\le b\le16$ we first use $\exp x=(\exp(x/4))^4$ and check the bound after this reduction. The tail estimate uses $\exp(-16\ell_2)$ directly with the division by $64$.

To evaluate the chords we use Machin's identity $\pi=16\arctan(1/5)-4\arctan(1/239)$. We take $52$ terms of each alternating series and bound the remainder by the first omitted term. In $d_j^2=2(1-\cos\theta_j)$ we reduce the angle modulo $2\pi$ to $[-\pi,\pi]$. The cosine expansion through degree $90$ has error at most $4^{92}/92!<10^{-68}$. The endpoint signs in Proposition~\ref{roots} use the displayed decimals as exact rational numbers.

\section*{Acknowledgements}
\begin{sloppypar}
The first named author is partially supported by the National Key Research and Development Program of China (NKPs) [Grant Number 2024YFA1013201], the Natural Science Foundation of Chongqing (NSFCQ) [Grant Number \mbox{CSTB2024NSCQ-LZX0040}], and the Special Project of Chongqing Municipal Science and Technology Bureau [Grant Number 2025CCZ015].

\par\bigskip
\noindent\textbf{Declaration of AI use}\par\nobreak\smallskip

This manuscript was prepared and revised with the assistance of OpenAI's Codex, including help with proof analysis, mathematical exposition, notation, reference checking, and typesetting. The authors take full responsibility for the content.
\end{sloppypar}

\urlstyle{same}

\end{document}